\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Autonomous gates after independent amplitude damping},pdfauthor={Mark Gladden},pdfsubject={C135 exact autonomous GKLS classification}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\AD}{AD}
\DeclareMathOperator{\alg}{alg}
\DeclareMathOperator{\spanC}{span}
\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\ad}{ad}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\rad}{rad}
\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathrm K}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\U}{\mathcal U}
\newcommand{\LL}{\mathcal L}
\newcommand{\Nrm}{\mathrm N}
\newcommand{\Id}{\mathrm{id}}
\newcommand{\vac}{\mathrm{vac}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\title{Autonomous gates after independent amplitude damping}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{8 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Which unitaries can follow independent amplitude damping on a full qubit register and retain an exact autonomous realization? For strictly interior survival probabilities, precisely products of local damping-basis phases admit a finite-time realization by one time-independent Gorini--Kossakowski--Lindblad--Sudarshan generator on the same register. The exact classification imposes no generator-strength bound. With noiseless sites, arbitrary joint unitaries are additionally allowed only within the entirely noiseless subsystem. An endpoint test from the established quantum-semigroup support theorem also excludes every nontrivial physical site permutation for any mixture of zero and positive finite local dephasing. For strictly interior pure amplitude damping, we prove an explicit support-to-channel trace-distance bound with square-root leakage dependence. For each fixed finite bound on the dimensionless generator, this gives a positive leakage floor for forbidden targets by compactness. The floor is qualitative unless a positive endpoint-distance bound is independently certified; no computed global threshold or finite-data certificate is supplied. Conjugated damping, switched control and single-excitation encoding distinguish the hypotheses.
\end{abstract}
\vspace{0.8em}]

\section{Introduction}\label{sec:intro}
A gate after relaxation defines a quantum channel, but a single fixed open-system generator need not realize that ordered composition. This distinction matters when replacing a circuit by an autonomous noise model. We resolve it for independent qubit amplitude damping followed by an arbitrary full-register unitary.

An autonomous realization is an exact endpoint $\Phi=e^{T\LL}$ at finite $T>0$ for a time-independent GKLS generator on the same Hilbert space~\cite{gks,lindblad}. For the exact classification, we impose no locality, strength, unitality, reversibility, or prescribed-jump assumption. When every site's excited-state survival probability is strictly between zero and one, only products of local phase gates are admissible. Entangling diagonal gates and all nontrivial site permutations, including even permutations, are excluded. Unequal survival probabilities and spectral coincidences need no separate treatment.

Homogeneous semigroup embeddability differs from general channel divisibility~\cite{wolfcirac,davalos}. Every strictly interior target here has a switched, time-dependent GKLS implementation, so the autonomous obstruction does not certify environmental memory. Logarithm-based tests impose Hermiticity and trace preservation together with conditional complete positivity~\cite{wolfeisert}. Our Kraus-span argument instead constrains every hypothetical embedding without selecting a logarithm branch.

Two nearby results delimit the claim. Kraus et al. construct autonomous dynamics with conjugated lowering jumps $Vx_iV^\dagger$~\cite{kraus}, giving damping conjugated on both sides by a unitary channel. We fix the damping axes and append a unitary on one side. Vom Ende's Kraus-subspace criteria for division by an elementary damping-type channel establish prior art for Kraus-space division methods~\cite{vomende}. Our additional constraint is a continuous normalizer path for one autonomous generator, rather than finite factorization.

The starting support theorem is due to Fagnola and Rebolledo, with a finite-dimensional formulation by Fagnola and Mora~\cite{fagnolarebolledo,fagnolamora}. We include its trajectory proof to specify exactly what is used. The contribution presented here is the resulting endpoint test and its application to a full-register gate classification, together with noiseless-site and mixed-dephasing extensions. Products of lowering operators distinguish the full-register obstruction from the autonomous single-excitation routing construction.

A separate quantitative statement concerns leakage outside the exact Choi support of a strictly interior pure-amplitude-damping target. Its explicit trace-distance bound is combined with compactness of bounded sets of dimensionless GKLS generators. This yields a positive, target-dependent leakage floor at each fixed bound, not a global optimization result or an unbounded-generator separation theorem. The support-uniqueness consequence is an application of classical extremality machinery; see the exposition of Choi's criterion in Verstraete and Verschelde~\cite[Theorem~3]{verstraete}. No new general characterization of quantum channels is claimed.

\section{Model and exact classification}\label{sec:model}
Let $\mathcal H=(\C^2)^{\otimes N}$, where $N\geq1$ is finite. In the fixed local damping basis define
\begin{equation}\label{eq:ad}
\begin{aligned}
D_q&=\begin{pmatrix}1&0\\0&\sqrt q\end{pmatrix},
&J_q&=\sqrt{1-q}\ket0\bra1,\\
\AD_q(X)&=D_qXD_q^\dagger+J_qXJ_q^\dagger.
\end{aligned}
\end{equation}
Thus $q$ is the excited-state \emph{survival} probability, not the decay probability. Write
\begin{equation}\label{eq:target}
\D_{\boldsymbol q}=\bigotimes_{i=1}^N\AD_{q_i},\qquad
\Phi_U=\U\circ\D_{\boldsymbol q},\quad \U=\Ad_U.
\end{equation}
Composition acts from right to left. The target specifies the channel on every operator on $\mathcal H$, not just on states with at most one excitation.

A GKLS generator in Schr\"odinger form can be written
\begin{equation}\label{eq:gkls}
\begin{aligned}
\LL(X)&=GX+XG^\dagger+\sum_\alpha V_\alpha XV_\alpha^\dagger,\\
G&=-iH-\tfrac12\sum_\alpha V_\alpha^\dagger V_\alpha,
\qquad H=H^\dagger.
\end{aligned}
\end{equation}
All matrices and rates are finite. An auxiliary retained system, resets during the evolution, and time-dependent controls change the model.

\begin{theorem}[All finite registers]\label{thm:main}
Fix $N\geq1$ and $0<q_i<1$ for every $i$. The following are equivalent:
\begin{enumerate}
\item $\Phi_U=e^{T\LL}$ for some $T>0$ and some time-independent GKLS generator on $\mathcal H$.
\item There are real phases $\phi,\theta_1,\ldots,\theta_N$ such that
\begin{equation}\label{eq:allowed}
U=e^{i\phi}\bigotimes_{i=1}^N
\operatorname{diag}(1,e^{-i\theta_i}).
\end{equation}
\end{enumerate}
The equivalence also holds for $\D_{\boldsymbol q}\circ\U$.
\end{theorem}

The constructive direction is simple. Put $x_i=\ket0\bra1_i$, $n_i=x_i^\dagger x_i$, and $\gamma_i=-\log q_i$. For an endpoint time $T$, take
\begin{equation}\label{eq:construct}
\LL(X)=-\frac{i}{T}\left[\sum_i\theta_i n_i,X\right]
+\sum_i\frac{\gamma_i}{T}
\left(x_iXx_i^\dagger-\tfrac12\{n_i,X\}\right).
\end{equation}
The damping dissipators commute with one another and with the phase Hamiltonian superoperator. Their exponential is exactly~\eqref{eq:target}. Global phase does not affect the channel, and no uniqueness of this generator is asserted. Necessity occupies the next two sections.

\section{An endpoint test from Kraus support}\label{sec:test}
For a completely positive map $\Psi$, let $\K(\Psi)$ be the linear span of its Kraus operators. With a fixed vectorization convention, it is the inverse vectorization of the support of the Choi matrix
\begin{equation}
J(\Psi)=\sum_a\ket{K_a}\!\rangle\langle\!\bra{K_a}.
\end{equation}
It is therefore independent of the selected Kraus representation. A Kraus span is not in general closed under multiplication, and it must not be replaced by its generated algebra or its adjoint closure.

\subsection{The established support identity}
For~\eqref{eq:gkls}, define the unital, possibly non-self-adjoint algebra
\begin{equation}\label{eq:ag}
\A_G=\alg\{I,\ad_G^m(V_\alpha):m\geq0,\alpha\},
\qquad \ad_G(B)=[G,B].
\end{equation}
The support theorem gives, for every $t>0$,
\begin{equation}\label{eq:support}
\K(e^{t\LL})=e^{tG}\A_G,
\qquad [G,\A_G]\subseteq\A_G.
\end{equation}
The state-support versions are Fagnola--Rebolledo, Theorems 6--7, and Fagnola--Mora, Definition 1 and Theorems 2--3~\cite{fagnolarebolledo,fagnolamora}. Applying them to the semigroup tensored with an inert reference and an initial maximally entangled vector yields~\eqref{eq:support}. This use requires neither a faithful stationary state nor irreducibility.

For completeness, consider the positive Dyson expansion. Its $n$-jump contribution integrates rank-one Choi terms associated with
\begin{equation}\label{eq:traj}
\begin{aligned}
T_{\boldsymbol\alpha}(\boldsymbol s)
={}&e^{(t-s_n)G}V_{\alpha_n}e^{(s_n-s_{n-1})G}\cdots\\[-2pt]
&\hspace{3em}\cdots V_{\alpha_1}e^{s_1G},\\
&0<s_1<\cdots<s_n<t.
\end{aligned}
\end{equation}
There is also the no-jump operator $e^{tG}$. The expansion converges in finite dimension. A vector lies in the kernel of its positive Choi matrix precisely when its squared overlap with every trajectory integrates to zero. Each integrand is nonnegative. The overlap consequently vanishes almost everywhere on each time simplex, and continuity makes it vanish everywhere there. Thus the support is the span of all trajectory vectors; no cancellation is possible.

Factor $e^{tG}$ from the left and put
\begin{equation}
F_\alpha(s)=e^{-sG}V_\alpha e^{sG}.
\end{equation}
The remaining products are $F_{\alpha_n}(s_n)\cdots F_{\alpha_1}(s_1)$. Any linear functional annihilating these on the open ordered simplex defines an analytic scalar function of $n$ independent time variables. It vanishes on an open subset of $\mathbb R^n$, hence identically. Its derivatives at the origin recover every word in iterated commutators $\ad_G^m(V_\alpha)$, up to signs. Analytic continuation precedes differentiation, so the origin need not be inside the simplex. Conversely, the derivation rule gives $[G,\A_G]\subseteq\A_G$, so each $F_\alpha(s)$ and each product lie in $\A_G$. The no-jump term supplies $I$. This proves~\eqref{eq:support} directly and restates the established support argument.

\subsection{Normalization and the identity component}
For a unital complex matrix algebra $\A\subseteq M_d(\C)$, define
\begin{equation}\label{eq:normalizer}
\Nrm(\A)=\{M\in\operatorname{GL}(d,\C):M\A M^{-1}=\A\}.
\end{equation}
Its identity component in the ordinary matrix topology is denoted by $\Nrm(\A)^0$. Paths here remain inside this normalizer in $\operatorname{GL}(d,\C)$; they need not be unitary.

The no-jump term $e^{TG}$ already excludes embeddability if the Kraus span has no invertible matrix. Otherwise apply the following test.

\begin{proposition}[Necessary endpoint condition]\label{prop:test}
Let $K_0$ be any invertible matrix in $\K=\K(\Phi)$. If $\Phi$ is autonomously embeddable, then
\begin{equation}\label{eq:test}
\begin{gathered}
\A=K_0^{-1}\K\text{ is a unital associative algebra},\\
K_0\in\Nrm(\A)^0.
\end{gathered}
\end{equation}
If one invertible choice makes the normalized span an algebra, every other invertible choice gives the same algebra and the same normalizer and component test.
\end{proposition}
\begin{proof}
Suppose $\Phi=e^{T\LL}$. Equation~\eqref{eq:support} gives $K_0=e^{TG}b$ with $b\in\A_G$ invertible. Cayley--Hamilton puts $b^{-1}$ in $\A_G$, so
\begin{equation}
K_0^{-1}\K=b^{-1}\A_G=\A_G.
\end{equation}
The commutator invariance in~\eqref{eq:support}, used with both positive and negative parameters, implies $e^{sTG}\in\Nrm(\A_G)$.

Every invertible element of a finite-dimensional complex matrix algebra has a logarithm in that algebra. Indeed, choose a scalar logarithm near each of its finitely many nonzero eigenvalues and Hermite-interpolate the derivatives up to the required Jordan orders. The resulting polynomial $p$ satisfies $e^{p(b)}=b$. Thus
\begin{equation}\label{eq:path}
s\longmapsto e^{sTG}e^{s p(b)},\qquad 0\leq s\leq1,
\end{equation}
is a path in $\Nrm(\A_G)$ from $I$ to $K_0$. The second factor is in $\A_G^\times$, which normalizes $\A_G$. Keeping $b$ is essential: a chosen endpoint Kraus-span element need not be the unknown no-jump operator $e^{TG}$.

For choice independence, if $\K=K_0\A$ and $K_1\in\K$ is invertible, then $K_1=K_0a$ with $a\in\A^\times$. The same inverse and logarithm arguments give $K_1^{-1}\K=\A$ and $a\in\Nrm(\A)^0$. Multiplication by $a$ changes neither normalizer membership nor the component test.
\end{proof}

An intrinsic recovery formula is
\begin{equation}\label{eq:mult}
R(\K)=\{X:\K X\subseteq\K\}=\A
\quad\hbox{when }\K=K_0\A.
\end{equation}
Cancel $K_0$ and use $I\in\A$ to prove the equality. This gives linear equations for the candidate algebra from exact Kraus-span data. It is not a scalable tomography or rank-threshold claim.

The test is only necessary. For example, the qubit depolarizing channel $\Psi_\eta(X)=\eta X+(1-\eta)\tr(X)I/2$ at $\eta=-1/4$ has strictly positive Pauli probabilities $(1,5,5,5)/16$, hence full Choi rank. Its normalized Kraus span is $M_2(\C)$ and the test passes. Yet its real superoperator on Hermitian matrices has determinant $\eta^3<0$, whereas a real exponential has determinant $e^{T\tr\LL}>0$. It has no autonomous embedding. In the other direction, a channel with strictly positive weights on $I,X,Z$ alone fails the algebra condition directly: its normalized span is $\spanC\{I,X,Z\}$ and lacks $XZ$. Neither example needs a general classification theorem.

\section{The algebra of independent damping}\label{sec:proof}
Let $[N]=\{1,\ldots,N\}$, $x_\varnothing=I$, and
\begin{equation}\label{eq:an}
\begin{aligned}
x_S&=\prod_{i\in S}x_i,\qquad S\subseteq[N],\\
\A_N&=\spanC\{x_S:S\subseteq[N]\}\\
&\simeq\C[x_1,\ldots,x_N]/(x_1^2,\ldots,x_N^2).
\end{aligned}
\end{equation}
The variables commute. For distinct sites, $x_ix_j$ is nonzero (Fig.~\ref{fig:register}). More generally, $x_Sx_T=x_{S\cup T}$ for disjoint $S,T$ and is zero otherwise. These matrices are linearly independent, so $\dim\A_N=2^N$.

Set $D=\bigotimes_iD_{q_i}$. Every product Kraus direction occurs because $0<q_i<1$. Since $D_{q_i}^{-1}J_{q_i}$ is a nonzero multiple of $x_i$,
\begin{equation}\label{eq:kad}
\K(\Phi_U)=UD\A_N.
\end{equation}
The matrix $UD$ is invertible. Moreover,
\begin{equation}\label{eq:dpath}
D^s x_iD^{-s}=q_i^{-s/2}x_i,
\qquad 0\leq s\leq1,
\end{equation}
so $D\in\Nrm(\A_N)^0$. Proposition~\ref{prop:test} requires $UD\in\Nrm(\A_N)^0$ and therefore $U\in\Nrm(\A_N)^0$.

\subsection{A discrete permutation label}
Let $\mathfrak m$ be the span of all nonempty monomials. It is a nilpotent ideal, $\mathfrak m^{N+1}=0$, and $\A_N/\mathfrak m\simeq\C$. It is consequently the Jacobson radical. Its square is precisely the span of monomials of degree at least two. Both spaces are preserved by every complex algebra automorphism.

An automorphism $f$ induces an invertible map on $\mathfrak m/\mathfrak m^2$. Write
\begin{equation}
f(x_i)=\sum_j a_{ji}x_j+\text{terms of degree at least two}.
\end{equation}
The degree-two part of $f(x_i)^2=f(x_i^2)=0$ is
\begin{equation}\label{eq:squares}
2\sum_{j<k}a_{ji}a_{ki}x_jx_k=0.
\end{equation}
Independence of the degree-two monomials forces $a_{ji}a_{ki}=0$ for distinct $j,k$. Each column of $a$ has at most one nonzero entry. Invertibility gives exactly one nonzero entry in every row and column. Thus $a$ is monomial and determines a permutation of the degree-one lines.

This permutation label is locally constant on the group of monomial matrices, hence constant on each connected component of $\Nrm(\A_N)$ under conjugation. On the identity component it is the identity permutation. The statement is also valid at $N=1$, where the label is trivial.

\subsection{Unitarity fixes the remaining freedom}
The squarefree monomials are pairwise orthogonal in the Hilbert--Schmidt inner product. For $S\ne T$, the tensor trace of $x_S^\dagger x_T$ has a factor $\tr(x_i)$ or $\tr(x_i^\dagger)$, which is zero. Hence
\begin{equation}\label{eq:degreeone}
\mathfrak m\ominus\mathfrak m^2
=\spanC\{x_1,\ldots,x_N\}.
\end{equation}
Conjugation by a unitary normalizer preserves $\mathfrak m$ and $\mathfrak m^2$ and is a Hilbert--Schmidt isometry. It preserves~\eqref{eq:degreeone}, eliminating all higher-degree corrections in the images of the $x_i$. The monomial constraint and $\norm{x_i}_{\rm HS}^2=2^{N-1}$ therefore give
\begin{equation}\label{eq:unitnorm}
Ux_iU^\dagger=e^{i\theta_i}x_{\pi(i)}.
\end{equation}
For $U\in\Nrm(\A_N)^0$, the label forces $\pi=\Id$.

\par\begin{samepage}
Choose $V=\bigotimes_i\operatorname{diag}(1,e^{-i\theta_i})$. The unitary $V^\dagger U$ commutes with all $x_i$ and hence all $x_i^\dagger$. These operators generate every register matrix unit, so $V^\dagger U$ is scalar. This gives~\eqref{eq:allowed}; with~\eqref{eq:construct}, it proves Theorem~\ref{thm:main}'s first equivalence.\par
\end{samepage}

For the reverse order, the exact superoperator similarity
\begin{equation}\label{eq:reverse}
\U\circ(\D_{\boldsymbol q}\circ\U)\circ\U^{-1}
=\U\circ\D_{\boldsymbol q}
\end{equation}
transfers embeddability in both directions, since unitary similarity preserves GKLS form. No commutation of arbitrary $U$ with damping is assumed.

The proof separates two failures. The controlled-$Z$ gate preserves the vacuum but sends a local lowering operator to a lowering operator multiplied by another site's $Z$, outside $\A_N$. Its normalized Kraus span is still $\A_N$, but it fails normalizer membership. A physical site permutation $U_\pi$ does normalize $\A_N$, but has label $\pi$ and fails the identity-component requirement unless $\pi=\Id$. In particular, a three-cycle is excluded without a determinant-sign argument. The obstruction concerns paths inside the normalizer, not the connected full unitary group; a Hamiltonian path to a site permutation can leave the damping algebra's normalizer. Vacuum preservation alone cannot distinguish either example from the admissible gates; Appendix~\ref{app:pure} makes that weaker condition explicit.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_register_and_encoding.pdf}
\caption{Lowering on the full three-qubit register (left) and on a vacuum-plus-single-excitation encoding (right). Arrows lower one occupied site; their colors and line styles identify the site. In the full register, two different lowerings have a nonzero product, for example $x_1x_2\ket{110}=\ket{000}$. In the encoded space, every product $y_iy_j$ vanishes. This difference permits continuous mixing of encoded excitation modes but restricts the degree-one action of the full-register damping algebra to monomial matrices.}\label{fig:register}
\end{figure}

\subsection{Entirely noiseless subsystems}
\begin{corollary}[Noiseless-site classification]\label{cor:noiseless}
Let $q_i\in(0,1]$, $D=\{i:q_i<1\}$ and $F=\{i:q_i=1\}$. In the order $\mathcal H_D\otimes\mathcal H_F$, an autonomous same-register embedding exists if and only if
\begin{equation}\label{eq:noiseless}
U=e^{i\phi}\left(\bigotimes_{i\in D}\operatorname{diag}(1,e^{-i\theta_i})\right)\otimes W_F,
\end{equation}
where $W_F$ is any joint unitary on the entirely noiseless subsystem. The same holds with the gate before damping.
\end{corollary}
\begin{proof}
If $D$ is empty, a Hermitian logarithm realizes any unitary. Otherwise put $m=|D|$, $\A=\A_m\otimes I_F$, and
\[
D_0=\left(\bigotimes_{i\in D}\operatorname{diag}(1,\sqrt{q_i})\right)\otimes I_F.
\]
The Kraus span is $UD_0\A$. The invertible diagonal path $D_0^t$ scales every $x_i\otimes I_F$ by $q_i^{-t/2}$, so $D_0\in\Nrm(\A)^0$. Proposition~\ref{prop:test} forces $U\in\Nrm(\A)^0$.

The radical and its square are $\mathfrak m_m\otimes I_F$ and $\mathfrak m_m^2\otimes I_F$. The algebra isomorphism $\A\simeq\A_m$ transfers the degree-two square-zero argument: every automorphism acts monomially on the radical modulo its square, with identity permutation label along a connected normalizer path. Tensoring the monomials with $I_F$ multiplies their Hilbert--Schmidt inner products by $\dim\mathcal H_F$. Thus
\[
\rad(\A)\ominus\rad(\A)^2=\spanC\{x_i\otimes I_F:i\in D\}.
\]
Unitary conjugation preserves this complement, giving
$U(x_i\otimes I_F)U^\dagger=e^{i\theta_i}(x_i\otimes I_F)$.
Remove $V_D=\bigotimes_{i\in D}\operatorname{diag}(1,e^{-i\theta_i})$. The unitary $(V_D^\dagger\otimes I_F)U$ commutes with every damped lowering and its adjoint. They generate $M(\mathcal H_D)\otimes I_F$, whose commutant is $I_D\otimes M(\mathcal H_F)$. Hence the remaining unitary is $I_D\otimes W_F$.

Conversely, choose $h_F=h_F^\dagger$ with $W_F=e^{-ih_F}$. Use
\[
H=T^{-1}\left[\left(\sum_{i\in D}\theta_i n_i\right)\otimes I_F+I_D\otimes h_F\right]
\]
and jumps $\sqrt{-\log(q_i)/T}\,(x_i\otimes I_F)$. The phase and noiseless Hamiltonian superoperators commute with the damping terms, so exponentiation gives~\eqref{eq:noiseless}. Equation~\eqref{eq:reverse} proves the reverse-order assertion.
\end{proof}
This argument does not take a continuity limit of the interior theorem. Joint gates wholly within $F$ are allowed; couplings between a damped site and $F$ are not.

\section{Routing with mixed local dephasing}\label{sec:dephasing}
Let $\mathcal Z_\lambda$ preserve qubit diagonal entries and multiply off-diagonal entries by $\lambda$. Kraus operators are $\sqrt{(1+\lambda)/2}\,I$ and $\sqrt{(1-\lambda)/2}\,Z$. In the usual damping--dephasing convention~\cite{siddhu}, the damping and dephasing probabilities are $1-q$ and $(1-\lambda)/2$.

For a physical site permutation $\pi$, define
\begin{equation}\label{eq:dephased}
\Phi_\pi=\Ad_{U_\pi}\circ\bigotimes_i(\mathcal Z_{\lambda_i}\circ\AD_{q_i}).
\end{equation}
\begin{corollary}[Mixed-dephasing routing obstruction]\label{cor:dephase}
For $0<q_i<1$ and $0<\lambda_i\leq1$ on every site,~\eqref{eq:dephased} has an autonomous same-register GKLS embedding if and only if $\pi=\Id$.
\end{corollary}
\begin{proof}
Write $K=\{i:\lambda_i=1\}$ and $M=\{i:\lambda_i<1\}$. On $K$ the normalized Kraus algebra is the lowering algebra; on $M$ the Kraus directions $D_q,ZD_q,x$ span the upper triangular algebra $\mathcal T_2$. Thus
\[
\A=\A_K\otimes\B_M,\qquad \B_M=\mathcal T_2^{\otimes|M|},
\]
and $\K(\Phi_\pi)=U_\pi D_0\A$, with $D_0$ the invertible product survival diagonal. Its diagonal conjugation path preserves $\A$, including the triangular factors, so $D_0\in\Nrm(\A)^0$. The endpoint test requires $U_\pi\in\Nrm(\A)^0$.

First, the unitary endpoint normalizes both $\A$ and $\A^\dagger$, and therefore
\[
\A\cap\A^\dagger=I_K\otimes\operatorname{Diag}_M.
\]
The number projector $n_i$ belongs to this intersection exactly when $i\in M$. Since physical permutations send $n_i$ to $n_{\pi(i)}$, $\pi$ must preserve $K$ and $M$. This adjoint argument is used only at the unitary endpoint, not along a possibly nonunitary normalizer path.

Second, let $\mathfrak m_K=\rad(\A_K)$. In the incidence basis $E_{ab}$ of $\B_M$, where $a_i\leq b_i$, the diagonal map onto $\C^{2^{|M|}}$ has kernel $\mathfrak r_M$ spanned by strict pairs. A product of $k$ strict pairs requires a strict Boolean-lattice chain of length $k$, so $\mathfrak r_M^{|M|+1}=0$. The quotient is semisimple, hence $\mathfrak r_M=\rad(\B_M)$. Moreover,
\begin{equation}\label{eq:mixed-radical}
\rad(\A)=\mathfrak m_K\otimes\B_M+\A_K\otimes\mathfrak r_M.
\end{equation}
The two ideals commute as ideals and are nilpotent, making their sum nilpotent. The quotient is $\C^{2^{|M|}}$, proving~\eqref{eq:mixed-radical}. A connected normalizer path fixes each primitive idempotent of this quotient. Any nonidentity permutation of $M$ moves a singleton-excitation idempotent, so $\pi|_M=\Id$.

Third, the center is $Z(\A)=\A_K\otimes I_M$. Indeed a central element of $\B_M$ commutes with every diagonal matrix unit and is diagonal. Commutation with incidence units on the covering edges of the connected Boolean lattice forces all its diagonal entries equal. Thus $Z(\B_M)=\C I_M$; expansion in a basis of the commutative $\A_K$ gives the stated center. Every normalizer path acts on this center and its radical modulo the square. The square-zero degree-two argument forces a monomial action with constant permutation label. At the endpoint the label is $\pi|_K$, so it too is identity. Empty $K$ or $M$ merely removes the corresponding argument.

Conversely, identity routing is realized by the damping generator and commuting dephasing terms
\begin{equation}\label{eq:dephase-rate}
\LL_{\rm deph}(X)=\sum_i\kappa_i(Z_iXZ_i-X),\qquad
\kappa_i=-\frac{\log\lambda_i}{2T}\geq0.
\end{equation}
These multiply local coherences by $e^{-2\kappa_iT}=\lambda_i$.
\end{proof}
This includes strictly positive finite dephasing on every site and the pure-damping case. It classifies physical routing, not arbitrary appended gates.

\begin{proposition}[Necessary diagonal restriction]\label{prop:dephase-diagonal}
If every $q_i$ and $\lambda_i$ lies strictly between zero and one, autonomous embedding of $\Ad_U\circ\bigotimes_i(\mathcal Z_{\lambda_i}\circ\AD_{q_i})$ requires $U$ to be computationally diagonal. Every diagonal unitary passes this endpoint support test; this is not a sufficiency statement for GKLS embedding.
\end{proposition}
\begin{proof}
Here $\K(\Phi_U)=U\B_N$, so $U\in\Nrm(\B_N)^0$ is necessary. Unitarity implies that $U$ normalizes $\B_N\cap\B_N^\dagger$, the full diagonal algebra, hence $U$ is a monomial unitary. The quotient $\B_N/\rad(\B_N)\simeq\C^{2^N}$ records its basis permutation. Identity-component membership makes this permutation trivial, so $U$ is diagonal. Conversely, a diagonal phase path from $I$ to any diagonal $U$ scales each allowed incidence unit without changing its support and lies in $\Nrm(\B_N)$. No generator is constructed by this converse test.
\end{proof}
In particular, a diagonal controlled gate may pass the support test after positive dephasing while its autonomous embeddability remains unresolved.

\section{Constructions outside the theorem}\label{sec:controls}
\subsection{Conjugating the noise on both sides}
For an arbitrary unitary $V$, conjugating the independent damping generator replaces $x_i$ by $Vx_iV^\dagger$ and gives
\begin{equation}\label{eq:conjugated}
e^{T(\Ad_V\circ\LL_{\rm AD}\circ\Ad_{V^\dagger})}
=\Ad_V\circ\D_{\boldsymbol q}\circ\Ad_{V^\dagger}.
\end{equation}
This is autonomous even for entangling $V$. Kraus et al. use precisely this kind of conjugated lowering construction for dissipative state preparation~\cite[Sec.~IV]{kraus}. Equation~\eqref{eq:conjugated} differs from the one-sided target~\eqref{eq:target}; holding the input axes fixed is essential.

\subsection{Switching in time}
First run the independent damping generator for one interval. Then run a Hamiltonian whose exponential is $U$ for a second interval. The endpoint is exactly $\Phi_U$. Each interval is GKLS, so the protocol is CP-divisible with a time-dependent generator. This simple construction shows why an exclusion of a single time-independent generator is compatible with finite factorization and infinitesimal divisibility~\cite{wolfcirac,davalos,vomende}. Even if finite divisibility excludes unitary factors, one has
\begin{equation}\label{eq:nontrivial-division}
\Phi_U=(\U\circ\D_{\sqrt{\boldsymbol q}})
\circ\D_{\sqrt{\boldsymbol q}},
\end{equation}
where the square root is componentwise. Both factors are nonunitary for $0<q_i<1$: each sends an excited pure input to a mixed state. This factorization does not give one homogeneous embedding. A gate-noise model derived from a chosen simultaneous generator is also a different task from excluding every generator for a fixed ordered endpoint~\cite[Sec.~IV.A, Eq.~(9), and App.~B, Eq.~(B7)]{malekakhlagh}.

\subsection{Routing an encoded excitation}\label{sec:encoding}
Consider instead the $(N+1)$-dimensional space spanned by $\ket\vac,\ket1,\ldots,\ket N$. Define $y_i=\ket\vac\bra i$. Now $y_iy_j=0$ for every pair. Arbitrary invertible mixing of the $y_i$ preserves this algebra, so the degree-two argument~\eqref{eq:squares} imposes no monomial restriction (Fig.~\ref{fig:register}).

For any Hermitian $h$ on the excitation sector, take $H=0\oplus h$ and equal-rate jumps $\sqrt\gamma\,y_i$. The dissipator is invariant under arbitrary unitary changes of the excitation basis, and hence commutes with $-i[H,\cdot]$. At time $T$ it gives
\begin{equation}\label{eq:encoded}
\begin{aligned}
e^{T\LL}&=\Ad_{1\oplus e^{-iTh}}\circ\mathcal E_q,
\qquad q=e^{-\gamma T},\\
K_0(\mathcal E_q)&=\operatorname{diag}(1,\sqrt q I_N),\\
K_i(\mathcal E_q)&=\sqrt{1-q}\,y_i.
\end{aligned}
\end{equation}
Every unitary on the excitation sector has a Hermitian logarithm, so this realizes arbitrary encoded routing autonomously. Multiple-excitation sectors distinguish this success control from Theorem~\ref{thm:main}.

\section{Support leakage at bounded strength}\label{sec:leakage}
This section returns to the strictly interior \emph{pure-amplitude-damping} target $\Phi_*=\Ad_U\circ\D_{\boldsymbol q}$, with $0<q_i<1$ and arbitrary $U$. It does not automatically extend to the mixed-dephasing or noiseless-site channels above. Put $d=2^N$, $\rho_*=J(\Phi_*)/d$, and let $P$ be its exact orthogonal support projector. Write $Q=I-P$. For any CPTP map $\Psi$, set
\begin{equation}\label{eq:leakage-def}
\rho=J(\Psi)/d,\qquad \ell=\tr(Q\rho),\qquad
k_{\boldsymbol q}=\prod_i(1+2q_i).
\end{equation}
The norm $\norm\cdot_1$ is the trace norm without a factor of one half. Thus $0\leq\ell\leq1$. Leakage is relative to the fixed target support, not a fitted numerical rank. Throughout this section we use output-first vectorization $\ket A\!\rangle=\sum_{a,b}A_{ab}\ket a_{\rm out}\ket b_{\rm in}$; partial trace is over the output factor. A tensor swap converts the inherited input-first numerical convention without changing spectra or trace norms.

\begin{proposition}[Support-to-channel stability]\label{prop:stability}
Every CPTP $\Psi$ satisfies
\begin{equation}\label{eq:stability}
\begin{aligned}
\norm{\rho-\rho_*}_1
&\leq(k_{\boldsymbol q}+1)\sqrt{4\ell-3\ell^2}\\
&\leq2(k_{\boldsymbol q}+1)\sqrt\ell.
\end{aligned}
\end{equation}
In particular, zero leakage implies $\Psi=\Phi_*$.
\end{proposition}
\begin{proof}
For one site use the orthonormal Kraus-span directions
\[
E_0=\frac{\operatorname{diag}(1,\sqrt q)}{\sqrt{1+q}},\qquad E_1=\ket0\bra1.
\]
Their tensor products followed by $U$ give an orthonormal support basis. Let $V:\C^d\to\C^d\otimes\C^d$ be the corresponding isometry. For supported matrices the map $F(X)=\tr_{\rm out}(VXV^\dagger)$ is the tensor product of local maps, after naturally regrouping the tensor factors. In this convention,
$\tr_{\rm out}(\ket{E_a}\!\rangle\langle\!\bra{E_b})=(E_b^\dagger E_a)^T$; the output unitary cancels under partial trace. Applying this identity site by site and regrouping all output and input factors gives the tensor product. Directly,
\begin{equation}\label{eq:local-F}
F_i\!\begin{pmatrix}a&b\\c&e\end{pmatrix}
=\begin{pmatrix}
a/(1+q_i)&b/\sqrt{1+q_i}\\
c/\sqrt{1+q_i}&e+q_i a/(1+q_i)
\end{pmatrix}.
\end{equation}
It is invertible, with
\begin{equation}\label{eq:local-inverse}
F_i^{-1}(Y)=A_iYA_i-q_iY_{00}\ket1\bra1,\quad
A_i=\operatorname{diag}(\sqrt{1+q_i},1).
\end{equation}
Equivalently, $F_i^{-1}=\Ad_{A_i}-\Ad_{B_i}$ with $B_i=\sqrt{q_i}\ket1\bra0$. Sandwiching bounds the first term's trace norm by $(1+q_i)\norm Y_1$, while block compression bounds the second by $q_i\norm Y_1$. These inequalities hold also with an arbitrary ancilla: replace $A_i$ by $A_i\otimes I$ and $Y_{00}$ by its operator block. Applying the factors successively gives, for Hermitian $Y$,
\begin{equation}\label{eq:inverse-bound}
\norm{F^{-1}(Y)}_1\leq k_{\boldsymbol q}\norm Y_1.
\end{equation}
The constant can grow exponentially in $N$; no dimension-efficient estimate is claimed. This inverse-map constant is exact. The trace-norm-one input $\ket{0\cdots0}\bra{0\cdots0}$ has inverse $\bigotimes_i\operatorname{diag}(1+q_i,-q_i)$, of trace norm $k_{\boldsymbol q}$.

Set $A=P\rho P$ and $R=\rho-A$. Trace preservation gives
$\tr_{\rm out}(A-\rho_*)=-\tr_{\rm out}R$.
Both $A$ and $\rho_*$ are supported in $P$. Conjugation by $V$ preserves their trace norm, and partial trace is trace-norm contractive on the Hermitian $R$. Applying~\eqref{eq:inverse-bound} yields
\[
\norm{A-\rho_*}_1\leq k_{\boldsymbol q}\norm R_1,
\qquad \norm{\rho-\rho_*}_1\leq(k_{\boldsymbol q}+1)\norm R_1.
\]
To bound $R$, purify $\rho$ by a unit vector $\ket\psi$ and put $\ket\varphi=(P\otimes I)\ket\psi$, without normalizing. For $0<\ell<1$, use orthogonal unit directions $a,b$ so that $\psi=\sqrt{1-\ell}\,a+\sqrt\ell\,b$ and $\varphi=\sqrt{1-\ell}\,a$. The difference of the two pure-state operators is represented on their span by
\[
\begin{pmatrix}0&\sqrt{\ell(1-\ell)}\\
\sqrt{\ell(1-\ell)}&\ell\end{pmatrix}.
\]
Its trace norm is $\sqrt{4\ell-3\ell^2}$. Tracing out the purifying ancilla gives $R$, so Hermitian trace-norm contraction proves~\eqref{eq:stability}. The cases $\ell=0,1$ follow directly. Finally $\sqrt{4\ell-3\ell^2}\leq2\sqrt\ell$.
\end{proof}
The zero-leakage statement is a support-uniqueness consequence of the invertible supported marginal map. It is consistent with the classical Kraus-product linear-independence criterion for extreme channels~\cite[Theorem~3, crediting Choi]{verstraete}; the quantitative estimate and its scope should be distinguished from that established background.

The square-root exponent cannot generally be replaced by a linear leakage bound. For one qubit at fixed interior $q$, rotate the output of $\AD_q$ by $e^{-itX}$, with $X$ the Pauli matrix, and keep the unrotated target projector. Direct $4\times4$ matrices give
\[
\ell=\frac{\sin^2t}{1+q},\qquad
(\rho-\rho_*)_{00,10}=\frac{i\sin t\cos t}{2}.
\]
Testing against the norm-one Hermitian off-diagonal sign matrix yields $\norm{\rho-\rho_*}_1\geq|\sin t\cos t|$. Distance is therefore of order $|t|$ while leakage is of order $t^2$. This establishes the exponent limitation, not optimality of the prefactor in~\eqref{eq:stability}.

\begin{proposition}[Positive floor at bounded dimensionless strength]\label{prop:bounded}
Fix finite $B\geq0$ and let
\[
\mathcal G_B=\{L\text{ same-register GKLS}:\ \norm L_{2\to2}\leq B\},
\]
where the norm is induced by the Hilbert--Schmidt norm. Time is absorbed into $L$: for a physical generator, $L=T\LL$. Suppose $U$ is forbidden by Theorem~\ref{thm:main}. Then
\begin{equation}\label{eq:delta}
\Delta_B=\min_{L\in\mathcal G_B}\norm{J(e^L)/d-\rho_*}_1>0,
\end{equation}
and every $L\in\mathcal G_B$ obeys
\begin{equation}\label{eq:floor}
\tr[QJ(e^L)/d]\geq\frac{\Delta_B^2}{4(k_{\boldsymbol q}+1)^2}.
\end{equation}
\end{proposition}
\begin{proof}
In finite dimension the GKLS cone is closed: Hermiticity preservation and trace annihilation are closed linear conditions, and conditional complete positivity is a closed positive-semidefinite condition on the Choi matrix restricted orthogonally to $\ket I\!\rangle$~\cite{gks,lindblad,wolfeisert}. Intersecting this cone with a closed bounded norm ball gives compact $\mathcal G_B$. Its continuous exponential image is compact; no convexity of this image is asserted or used. The exact classification excludes $\Phi_*$ from that image. The trace-distance minimum is therefore strictly positive. Apply~\eqref{eq:stability} and square the nonnegative quantities to obtain~\eqref{eq:floor}.
\end{proof}
For $\delta=\Delta_B/(k_{\boldsymbol q}+1)$, one has $0<\delta<1$ because $\Delta_B\leq2$ and $k_{\boldsymbol q}>1$. The first line of~\eqref{eq:stability} also gives the slightly stronger floor
\begin{equation}\label{eq:root-floor}
\ell\geq\frac{2-\sqrt{4-3\delta^2}}{3}\geq\frac{\delta^2}{4}.
\end{equation}
No useful explicit positive value of $\Delta_B$ for arbitrary $B$, or computed global threshold, is provided here. Appendix~\ref{app:net} gives a certified finite-cover route, not an executed algorithm.

\emph{The bound is on dimensionless generator strength.} A bound on $\norm\LL$ with unrestricted evolution time is insufficient: rescaling $\LL$ and $T$ preserves $T\LL$. One needs a bound on $T\norm\LL$, for example from a generator-norm bound together with fixed or bounded evolution time. Fixed time alone does not bound generator strength. The floor depends on the target and on $B$, with no claim uniform as $q_i\to1$, as $U$ approaches an allowed gate, or as $B\to\infty$. If a separately justified approximate projector obeys $\norm{\widetilde P-P}_{\rm op}\leq\epsilon$, its measured leakage differs by at most $\epsilon$. This does not estimate $\epsilon$ from data or account automatically for uncertain $U$ and $\boldsymbol q$.

\section{Exact support and boundary cases}\label{sec:limits}
\subsection{Full-rank perturbations remove this test}
For $d=2^N$, let $\mathcal R(X)=\tr(X)I_d/d$ and
\begin{equation}\label{eq:replacement}
\Phi_{U,\varepsilon}=(1-\varepsilon)\Phi_U+\varepsilon\mathcal R,
\qquad 0<\varepsilon\leq1.
\end{equation}
With the unnormalized Choi convention, $J(\mathcal R)=I_{d^2}/d$. Consequently $J(\Phi_{U,\varepsilon})$ is positive definite for every $\varepsilon>0$. Its Kraus span is $M_d(\C)$, whose normalizer is the connected group $\operatorname{GL}(d,\C)$. Proposition~\ref{prop:test} is then vacuous. Figure~\ref{fig:spectrum} displays this change for a two-qubit SWAP endpoint.

The new result supplies a separate conditional restriction for forbidden $U$. Since $\rank P=d$, replacement mixing has exact target-support leakage $\ell_\varepsilon=\varepsilon(1-1/d)$, to which Proposition~\ref{prop:bounded} applies if $\norm{T\LL}_{2\to2}\leq B$. For this known family the direct distance identity also gives
\[
\varepsilon\geq\frac{\Delta_B}{\norm{I/d^2-\rho_*}_1}
\]
as a necessary condition, often stronger than the leakage conversion. Neither route computes $\Delta_B$ or proves embedding above its threshold. Thus Figure~\ref{fig:spectrum}'s full-rank perturbation remains constrained at bounded strength even though the original normalizer test is vacuous for every $\varepsilon>0$.

Vacuity of this test does not establish embeddability of the perturbed channel. Nor does it imply that every forbidden target lies arbitrarily close to an embeddable one. The exact normalizer test supplies no such estimate. Section~\ref{sec:leakage} instead bounds leakage relative to the fixed interior target support and gives a positive floor at each fixed dimensionless-generator bound. It does not give a uniform unbounded-generator separation or a generic finite-data certificate. A small fitted Choi eigenvalue is not an exact zero, and finite-data support certification would require additional assumptions. Approximate tomography-based Lindblad fitting addresses a separate problem~\cite[Apps.~A.2 and C.2]{onorati}.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure2_support_perturbation.pdf}
\caption{Normalized Choi spectrum of two-site damping with $(q_1,q_2)=(0.55,0.80)$, followed by SWAP and mixed with maximally mixed replacement~\eqref{eq:replacement}. At $\varepsilon=0$, four eigenvalues are nonzero and twelve vanish; for $\varepsilon>0$, the latter equal $\varepsilon/16$ (black). Full Choi support makes the endpoint test vacuous. The spectrum is independent of the appended unitary; the unperturbed support subspace depends on that gate. These exact curves (Appendix~\ref{app:spectrum}) alone give no embeddability verdict; the bounded-strength restriction in Section~\ref{sec:leakage} uses leakage relative to the unperturbed support.}\label{fig:spectrum}
\end{figure}

\subsection{Endpoints of the damping parameters}
If any $q_i=0$, the channel is singular as a linear superoperator. It cannot be a finite-time matrix exponential, independently of the support argument. If all $q_i=1$, there is no damping and every unitary is a Hamiltonian endpoint. Mixed noiseless patterns are classified by Corollary~\ref{cor:noiseless}. The full set of Kraus directions in~\eqref{eq:kad} disappears at a noiseless site, so its additional tensor-algebra and commutant proof is necessary; a limiting argument cannot retain the interior theorem's hypotheses.

As every $q_i\to1$, a forbidden $\Phi_U$ can approach the allowed unitary channel $\Ad_U$ arbitrarily closely. Thus no positive separation uniform over that parameter limit follows. Complete dephasing $\lambda_i=0$ is likewise singular and outside Corollary~\ref{cor:dephase}. Finite-temperature damping, arbitrary correlated noise, and a general appended-gate classification with local dephasing remain separate questions.

\section{Verification and conclusion}\label{sec:verification}
The all-register results are analytic. A fresh bounded Lean 4.35.0 replay of the unchanged baseline passed ten positive modules, 36 named declarations and four expected-false controls. The extension replay passed eleven positive modules and 40 audited named declarations, with the same four false controls. Only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} occur. 

The new module proves the inverse and uniqueness of four supported marginal coordinates for nonzero complex $s$. It does not formalize physical probability substitution, positivity, the Choi identification, trace norms, tensor norm estimates or compactness. The inherited Lean scope also excludes the support theorem, continuous normalizer argument, all-register GKLS classification, noiseless-site corollary and mixed-dephasing routing proof. Eleven positive and four expected-false source modules give fifteen authored modules in total, not fifteen proved physical theorems.

The fixed-seed NumPy/SciPy diagnostic checks $N=1,2,3$, including SWAP and controlled-$Z$ targets at $N=2$, analytic support projectors, supported matrix units, the tensor inverse, inverse-norm saturation, 120 random CPTP maps, 25 near-target mixtures and 20 GKLS endpoints. Five finite generator-pair comparisons check both the historical exponential estimate and the channel-contraction estimate in Appendix~\ref{app:net}. These are finite floating-point checks, not proofs, global lower bounds or a certified covering net. The inherited two figures and exact analytic controls are preserved. Current receipts and reproduction commands are identified in \mbox{\path{REPRODUCIBILITY.md}}, with formal boundaries in \path{LEAN_SCOPE.md}.

An exact same-register autonomous realization of fixed-basis independent damping allows only local phases on damped sites, together with arbitrary joint evolution wholly within a noiseless subsystem. Mixed finite dephasing still excludes nontrivial physical routing; with every site dephased, diagonality is necessary but is not proved sufficient for arbitrary gates. For strictly interior pure damping, support-to-channel stability and a bound on $T\norm\LL$ yield a qualitative positive leakage floor. No uniform unbounded-generator result or finite-data certification follows. Switching, rotating the damping axes and excitation encoding change the model.

\appendix
\section{A weaker pure-state check}\label{app:pure}
For strictly interior product damping, the vacuum is the unique input state with pure output. For a pure input $\ket\psi$, output purity makes every Kraus vector collinear. The span contains $D$ and nonzero multiples of $Dx_i$, with $D$ invertible. Thus $x_i\ket\psi=c_i\ket\psi$. Nilpotence forces $c_i=0$, and the common kernel of all $x_i$ is the vacuum line. A mixed input cannot have pure output because the positive no-jump contribution $D\rho D^\dagger$ has the same rank as $\rho$. Postcomposition by $U$ leaves this uniqueness of the input unchanged.

If $\Phi_U=e^{T\LL}$, consider the trajectory $\rho(t)$ from the vacuum. The no-jump contribution over any positive interval is invertible, so state rank cannot decrease. Its pure endpoint at $T$ forces purity throughout $[0,T]$. The real-analytic function $\tr(\rho(t)^2)-1$ vanishes on an interval and therefore for all $t\geq0$. For each $s\geq0$, the endpoint map takes $\rho(s)$ to the pure state $\rho(s+T)$. The unique-pure-output-input property forces $\rho(s)=\ket\vac\bra\vac$. In particular, $U$ preserves the vacuum line.

For $N=1$, that condition and unitarity already force a diagonal gate. It leaves both controlled-$Z$ and site permutations possible for larger registers, so it cannot replace the full-channel argument. Pure stationary-state and subsystem conditions have an established literature~\cite{kraus,ticozzi}; this cross-check is not a separate claim of novelty for the one-qubit case.

\section{Exact spectrum used in Figure 2}\label{app:spectrum}
The one-qubit Kraus vectors $D_q$ and $J_q$ are orthogonal, with squared Hilbert--Schmidt norms $1+q$ and $1-q$. The \mbox{nonzero} eigenvalues of the normalized Choi state $J(\D_{\boldsymbol q})/2^N$ are therefore
\begin{equation}\label{eq:eigen}
w_{\boldsymbol\sigma}=2^{-N}\prod_{i=1}^N(1+\sigma_iq_i),
\qquad \sigma_i\in\{-1,+1\}.
\end{equation}
The other $4^N-2^N$ eigenvalues are zero. Appending $U$ conjugates the Choi matrix on the output factor, preserving its spectrum. Replacement mixing gives
\begin{equation}
\begin{cases}
(1-\varepsilon)w_{\boldsymbol\sigma}+\varepsilon/4^N,
&2^N\text{ values},\\
\varepsilon/4^N,
&4^N-2^N\text{ values}.
\end{cases}
\end{equation}
For the parameters of Fig.~\ref{fig:spectrum}, the four initial positive values are $0.6975$, $0.2025$, $0.0775$, and $0.0225$. The plotting script also forms the Kraus Choi matrix directly and checks agreement with this formula.

\section{A certified finite-cover route}\label{app:net}
Let $\{L_j\}$ be an $\eta$-net of $\mathcal G_B$ in $\norm\cdot_{2\to2}$, with centers in $\mathcal G_B$. Suppose $a_j$ are certified lower bounds on $\norm{J(e^{L_j})/d-\rho_*}_1$. Then
\begin{equation}\label{eq:net}
\Delta_B\geq\max\{0,\min_j a_j-d\eta\}.
\end{equation}
To justify the covering constant, for GKLS $L,M$ apply Duhamel's identity to the normalized maximally entangled state. Write $\rho_s=J(e^{sM})/d$. In output-first order,
\begin{equation}
\begin{split}
\frac{J(e^L)-J(e^M)}{d}
=\int_0^1 &(e^{(1-s)L}\otimes\Id)\\[-2pt]
&\bigl[((L-M)\otimes\Id)\rho_s\bigr],ds.
\end{split}
\end{equation}
The bracketed matrix is Hermitian, and the channel to its left contracts trace norm. On the $d^2$-dimensional Choi space the trace norm is at most $d$ times the Hilbert--Schmidt norm. The induced Hilbert--Schmidt norm is unchanged by tensoring the superoperator with the identity, while $\norm{\rho_s}_2\leq1$. Consequently
\begin{equation}\label{eq:channel-cover}
\norm{J(e^L)/d-J(e^M)/d}_1\leq d\norm{L-M}_{2\to2}.
\end{equation}
For any $L\in\mathcal G_B$, choose a net center at distance at most $\eta$ and apply the triangle inequality to obtain~\eqref{eq:net}. A strictly positive right-hand side gives an explicit certified threshold through Proposition~\ref{prop:bounded}.

The constant in~\eqref{eq:channel-cover} does not depend on $B$; boundedness remains essential to compactness and finite covering. Finite nets exist, but constructing and certifying one may be very expensive. Random or optimized samples are not covering nets and supply no lower certificate. No scalable algorithm, completed numerical net, or certified positive global distance is claimed.

\end{document}